\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,amsmath,amsthm,geometry,microtype,hyperref}
\hypersetup{colorlinks=true,linkcolor=black,urlcolor=black,citecolor=black,pdfauthor={Tuomas Peronvuo},pdftitle={Rational rigidity and full-dimensional distortion of finite-state dimension for continued fractions}}
\newtheorem{thm}{Theorem}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\calV}{\mathcal V}

\newcommand{\KL}{\mathrm{KL}}

\newcommand{\PGL}{\mathrm{PGL}}

\newcommand{\SL}{\mathrm{SL}}

\newcommand{\eps}{\varepsilon}

\newcommand{\co}{\operatorname{co}}
\author{Tuomas Peronvuo}
\date{1 January 2027}
\title{Rational rigidity and full-dimensional distortion\\of finite-state dimension for continued fractions}
\begin{document}
\maketitle
\begin{abstract}
We address questions of Nandakumar, Pulari and Akhil S. A rational fractional-linear map preserves their continued-fraction finite-state dimension at every irrational point exactly when its primitive integral matrix has determinant $\pm1$. In every other case, both strict inequalities hold on sets of Hausdorff dimension one in every interval. This remains true for the corresponding strong dimension. For their full-past payoff rule, every failure of normality permits positive exponential growth along a subsequence. We prove a variational principle for both gambling thresholds with any positive quasi-Bernoulli reference law, derive a strong context formula, and distinguish two block entropy conventions.
\end{abstract}

\section{Setting and statements}

Write $x=[a_0;a_1,a_2,\ldots]$ and let $\gamma$ be the digit law of Gauss measure $dx/((1+x)\log 2)$ on $(0,1)$. Logs in this paper are natural. At precision $K\ge1$ keep digits $1,\ldots,K$ and replace every larger digit by $*$. Write $\gamma_K$ for the resulting stationary reference law, $y=y^{(K)}(x)$ for the visible sequence, and
\[
  p_{K,r}(a\mid v)=\gamma_K(va)/\gamma_K(v),\qquad |v|=r.
\]
For a law $P$ of context $v$ and next symbol $a$, set
\[
 H_r(P)=H_P(a\mid v),\qquad J_{K,r}(P)=-\sum_{v,a}P(v,a)\log p_{K,r}(a\mid v).
\]
Use the same notation on stationary processes via their marginals. With $P_n$ the empirical law of the first $n$ sliding $(r+1)$-words, put
\[
 D(x)=\inf_{K\ge1,\ r\ge0}\liminf_{n\to\infty}
             \frac{H_r(P_n)}{J_{K,r}(P_n)} .
 \label{definition}\tag{1}
\]
This is the dimension in \cite[Definitions 9--10 and Corollary 15]{NPA}. It equals the infimum of exponents $s$ allowing unbounded capital along a subsequence when the bet $\beta(a\mid v)$ depends only on the context and the payoff multiplier is $\beta(a\mid v)/p_{K,r}(a\mid v)^s$. Write $D^+$ for the analogous infimum requiring capital tending to infinity. We ignore the integer part and finitely many starting symbols.

\begin{thm}[Rational rigidity]\label{rigid}
Let $A\in\PGL_2(\Q)$ have primitive integral representative of absolute determinant $m$. If $m=1$, both $D$ and $D^+$ are invariant under $A$. If $m>1$, for every nonempty open interval $I$ each of the sets
\begin{align*}
 &\{x\in I\setminus\Q : D(Ax)>D(x),\ D^+(Ax)>D^+(x)\},\\
 &\{x\in I\setminus\Q : D(Ax)<D(x),\ D^+(Ax)<D^+(x)\}
\end{align*}
has Hausdorff dimension one. In fact both conclusions hold on restricting to points with equality of the ordinary and strong dimensions at each of the two arguments.
\end{thm}

Vandehey's normality theorem \cite{Van} guarantees preservation at dimension one. The exceptional sets above are Lebesgue null. We prove full Hausdorff dimension for a strict inequality, allowing its size to shrink.

\begin{thm}[Full-past detection]\label{detect}
For every continued-fraction nonnormal irrational there are a finite truncation, a deterministic finite-state gambler and $c>0$ with capital exceeding $\exp(c n)$ infinitely often at exponent one under the full-past payoff of \cite[Section 3]{NPA}. At a normal point every such gambler has nonpositive upper exponential growth rate.
\end{thm}

The two questions on rational invariance and full-past detection are posed in \cite[Section 8]{NPA}. Section~\ref{full} below gives the stronger variational statement behind Theorem~\ref{detect}.

\subsection{Context gamblers and the strong threshold}

For fixed $K,r$ let $V_{K,r}$ be the compact set of limit points of $P_n$. At these parameters the ordinary threshold is the minimum of $H_r/J_{K,r}$ on $V_{K,r}$. The strong threshold is
\begin{equation}\label{minimax}
 \max_{P\in\co V_{K,r}}\frac{H_r(P)}{J_{K,r}(P)}.
\end{equation}
The global thresholds take the infimum over $K,r$ in both cases. In particular $D=D^+$ whenever all visible word frequencies converge.

To see this, the per-symbol log capital for positive bets is
$F_s(P_n,\beta)=sJ_{K,r}(P_n)+\sum P_n(v,a)\log\beta(a\mid v)$ up to starting conventions. Its supremum at a given $P$ is $sJ_{K,r}(P)-H_r(P)$. Smoothing any optimizer by mixing in the uniform bet with weight $\eta$ loses at most $-\log(1-\eta)$. This proves the ordinary statement by choosing one limit point. For the strong lower bound, below \eqref{minimax} the payoff is negative at a convex combination and hence at some limit point for each positive bet. A zero bet on an observed transition ruins capital, and zeros on never observed transitions can be ignored in this argument. Above \eqref{minimax}, choose $\eta$ small so the optimized smoothed payoff is uniformly positive on the compact convex hull. Minimax for continuous affine-concave functions on compact convex sets gives a single positive bet with uniform positive payoff. This implies eventual exponential growth. Rational approximation preserves strict margins. The convex hull in \eqref{minimax} arises because one bet must work on every limiting law.

\subsection{A short witness}

The inverse branch $T_a(z)=1/(a+z)$ has matrix $\left(\begin{smallmatrix}0&1\\1&a\end{smallmatrix}\right)$. For $m\ge2$,
\begin{equation}\label{pair}
 x=[0;mb_1,mb_2,\ldots]\quad\Longrightarrow\quad
 mx=[0;b_1,m^2b_2,b_3,m^2b_4,\ldots].
\end{equation}
Indeed, conjugation of the matrix $T_{mb_1}T_{mb_2}$ by $\mathrm{diag}(m,1)$ gives $T_{b_1}T_{m^2b_2}$. Choose $(b_i)$ typical for independent fair symbols $1,2$ also under the two-step shift. At $K=1$ the input is constant, giving $D(x)=D^+(x)=0$. Every output alphabet retains an independent bit on odd sites, so even after conditioning on parity the limiting conditional entropy is at least $(\log 2)/2$.

For later use the Gauss conditional digit probability given backward coordinate $t\in[0,1]$ is
\begin{equation}\label{kernel}
 p_t(a)=\frac{1+t}{(a+t)(a+1+t)},\qquad p_t(*)=\frac{1+t}{K+1+t}.
\end{equation}
Indeed the natural extension has density $(\log 2)^{-1}(1+ut)^{-2}$ on the unit square, invariant by the change $(u,t)\mapsto(1/u-a,1/(a+t))$ on digit $a$. Integrating the conditional density over the digit intervals gives \eqref{kernel}. A finite visible context averages these probabilities. The cross-entropy on the output is thus at most $\log((2m^2+1)(2m^2+2))$. In particular,
\[
              D(mx)=D^+(mx)\ge
              \frac{\log 2}{2\log((2m^2+1)(2m^2+2))}>0 .
\] To obtain full Hausdorff dimension we use a different periodic insertion.

\section{The cost of a sparse periodic insertion}

Write $h_K=h(\gamma_K)$, $L=\pi^2/(6\log 2)$, $\lambda_m=(m+\sqrt{m^2+4})/2$, and $A_m=2\log\lambda_m$. For a stationary law $\rho$ on ordinary digits write $D[\rho]$ for the infimum of $H_r/J_{K,r}$ on its truncations. This equals both dimensions of every point generic for its visible laws.

\begin{lemma}\label{gauss}
We have $h_1>0.636$, $h_2>1$, $h_3>1.19$, and
$h_K<h_{K+1}\le\min(\log(K+2),L)$.
\end{lemma}
\begin{proof}
Conditioning on the entire exact past only decreases uncertainty. For $K=1,2,3$ respectively the probability vectors in \eqref{kernel} are majorized by
\[
 (2/3,1/3),\quad (1/2,1/3,1/6),\quad (1/2,1/4,1/6,1/12).
\]
For the last comparison the two largest entries sum to $1/(2+t)+(1+t)/(4+t)\le3/4$, and every entry is at least $1/12$. The entropy lower bounds follow by concavity. The full digit entropy rate is $L$. Indeed a cylinder of denominator $q_n$ has Gauss mass comparable to $q_n^{-2}$, and $\log q_n$ differs from $\sum_{i=0}^{n-1}-\log G^i x$ by at most $\log 2$, where $G(x)=\{1/x\}$. Integration against Gauss measure gives $L/2$ per summand, by the alternating square reciprocal series.

For strict increase, condition on all exact digits other than the current one. With $t$ the backward coordinate and $u'$ the future after this digit, its conditional masses are proportional to $(a+t+u')^{-2}$ by the same change of variables. Given also $a>K$, the alternatives $a=K+1$ and $a>K+1$ have probabilities bounded below by a positive constant depending on $K$. In the chain rule for a finer word conditioned on its coarser word we may further reveal all other exact digits at each site. This gives a positive entropy gain per site, since $\gamma(a>K)>0$.
\end{proof}

Let $\nu$ be the constant process $m,m,\ldots$ and let $\eta$ be the uniform two-phase process on the period $(1,m^2)$. Put $\rho_\eps=(1-\eps)\gamma+\eps\nu$ and $\sigma_\eps=(1-\eps)\gamma+\eps\eta$.

\begin{prop}\label{slope}
For each $m\ge2$,
\[
 \limsup_{\eps\downarrow0}\frac{1-D[\sigma_\eps]}{\eps}
 <\frac{A_m}{h_m}\le
 \liminf_{\eps\downarrow0}\frac{1-D[\rho_\eps]}{\eps}.
\]
\end{prop}
\begin{proof}
When a periodic sequence uses only visible exact digits, $J_{K,r}$ on its periodic law tends to the logarithmic cylinder cost per digit. In fact the successive conditional costs averaged over phase telescope under Ces\`aro summation to the block cost per digit. They converge since the compatible backward coordinates after $r$ given digits have diameter tending uniformly to zero, by continuant growth and \eqref{kernel}. For both periods here the limit is $A_m$, by the eigenvalue of $T_m$ and the conjugacy in \eqref{pair}. For $K=m$ on $\rho_\eps$, letting $r\to\infty$ in the entropy gives $(1-\eps)h_m$, since the entropy of the mixture label contributes at most $\log 2$ to each whole block. The denominator tends to $(1-\eps)h_m+\eps A_m$. Thus the deficit is at least $\eps A_m/((1-\eps)h_m+\eps A_m)$. This proves the right inequality.

On $\sigma_\eps$ write $\Delta_{K,r}=1-H_r/J_{K,r}$. Conditional entropy is concave, hence
\begin{equation}\label{bound}
 \frac{\Delta_{K,r}}{\eps}\le \frac{J_{K,r}(\eta_K)}{(1-\eps)h_K}.
\end{equation}
For $K\ge m^2$ the numerator on the right tends to $A_m$ as $r\to\infty$, independently of $K$. For any bounded range of $r$ the left hand side tends to zero uniformly in $K\ge m^2$. Indeed the conditional divergence $J_{K,r}-H_r$ is bounded above by the joint divergence from the Gauss $(r+1)$-law. By $\log u\le u-1$ this is at most
\[
 \eps^2\left(\sum_{|w|=r+1}\frac{\eta_K(w)^2}{\gamma_K(w)}-1\right).
\]
Only the same two exact words occur in the sum. Thus the upper slope over this entire alphabet range is at most $A_m/h_{m^2}<A_m/h_m$.

For $K<m^2$ the two letters are $1,*$. By \eqref{kernel} their probabilities are at least $1/3$ and $1/(K+1)$. Consequently $J_{K,r}(\eta_K)\le\frac12\log(3(K+1))$. If $m\le K<m^2$, this is strictly less than $A_m$ and $h_K\ge h_m$. If $3\le K<m$, then
\[
 \frac{\log(3(K+1))}{2h_K}\le\frac{\log m}{1.19}
 <\frac{2\log m}{L}<\frac{A_m}{h_m}.
\]
Here $L<2.38$. At $K=1,2$ the respective ratios are less than $1.41$ and $1.10$ by Lemma~\ref{gauss}. For $m=2$, $A_m/\log(m+1)>1.60$, while for $m\ge3$ it is at least $2\log 3/\log4>1.58$, by monotonicity of $\log m/\log(m+1)$. There are finitely many $K<m^2$ for a fixed $m$. Taking suprema in \eqref{bound} with these strict bounds proves the claim.
\end{proof}

\section{Exact concatenation at two scales}

For a digit word $w$ use the product $P(w)=\prod_i T_{w_i}$ in written order. Its columns are the previous and current convergents. Put $B=\mathrm{diag}(m,1)$.

\begin{lemma}\label{glue}
For all sufficiently large $j$ there is a prefix-free set $\mathcal W_j$ of at least $\exp(Lj-o(j))$ words, each of length $j+O_m(1)$, with the following properties. For every $w\in\mathcal W_j$ one has $BP(w)B^{-1}=P(w')$ for a positive digit word $w'$ of length $j+o(j)$. Both denominators equal $\exp(Lj/2+o(j))$. Both words have frequencies tending to the Gauss frequencies for every fixed visible word. All errors are uniform in the choices at level $j$.
\end{lemma}
\begin{proof}
Take a positive-measure set of $z$ with first digit $m+1$ on which both $z$ and $mz$ have converging Gauss word frequencies and $\log q_n/n\to L/2$, uniformly for each statistic. This follows by Gauss ergodicity, equivalence to Lebesgue measure, the logarithm identity of Lemma~\ref{gauss} and Egorov's theorem with summable losses over countably many statistics. Every length-$j$ cylinder meeting the set has length $\exp(-Lj+o(j))$. Keep one representative for each of these prefixes.

Append to each such prefix a bounded suffix making $P(w)$ the identity modulo $m$. The semigroup generated by the digit matrices modulo $m$ is a group by finiteness and invertibility. Choose a fixed inverse word for each residue. This changes $\log q_j$ by $O_m(1)$ and preserves prefix-freeness. Now
\[
 P(w)=\begin{pmatrix}p_-&p\\q_-&q\end{pmatrix},\qquad
 BP(w)B^{-1}=\begin{pmatrix}p_-&mp\\q_-/m&q\end{pmatrix}.
\]
The right hand side is integral of determinant $\pm1$, with $0<mp<q$ and $0<q_-/m<q$. The rational $mp/q$ is reduced and has two finite continued fractions of opposite determinant signs. Choose the one with the prescribed sign. The previous denominator in $(0,q)$ is uniquely determined by the determinant equation modulo $q$, and the previous numerator then follows. This proves the exact identity.

The rational $mp/q$ is within $m/q_j(z)^2$ of $mz$. The distance from $mz$ to either endpoint of its length-$k$ cylinder is at least $1/(4q_{k+2}(mz)^2)$, by the strictly interior closed cylinder two levels deeper and rational separation. Choose $k=j-o(j)$ with $q_{k+2}(mz)/q_j(z)\to0$ uniformly, possible by taking $j-k$ tending to infinity and dominating the uniform sublinear logarithmic errors. The rational is therefore interior to this cylinder and $w'$ shares the first $k$ digits. Its remaining length is $o(j)$ by Fibonacci growth and the bound on $q/q_k(mz)$. The required frequencies follow.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rigid}]
Fix $c>0$ small and concatenate, for consecutive $j$ starting sufficiently large, one freely chosen $w\in\mathcal W_j$ followed by $2\lfloor cj/2\rfloor$ copies of digit $m$. Conjugation of the products and \eqref{pair} give the expansion of $mx$ by concatenating $w'$ and the corresponding copies of $(1,m^2)$. This is an exact identity by passage to the limit of finite products acting on zero. There is no ambiguity of infinite continued fractions. The insertion frequency is $\eps=c/(1+c)$ in both sequences. Crossing a join affects at most a bounded number of tests per join for each fixed word, and an unfinished stage has negligible relative length. Thus the limiting laws are $\rho_\eps$ and $\sigma_\eps$ on every visible alphabet. Proposition~\ref{slope} proves the strict increase.

Let $S_J$ be the sum of the stage indices through $J$. The denominator of a concatenation lies between the product of the two denominators and twice that product. Each stage-$J$ cylinder of the construction therefore has length
$\exp(-(L+cA_m)S_J+o(S_J))$ uniformly. Its mass under independent uniform choices is at most $\exp(-LS_J+o(S_J))$. These cylinders have disjoint interiors. For a ball of radius $r$, take the last level at which the shortest cylinder has length greater than $r$. The ball meets at most four cylinders of this level, and the next level has $S_{J+1}/S_J\to1$. The mass distribution bound gives Hausdorff dimension at least
\[
                   \frac{L}{L+cA_m}.
\]
Taking $c\downarrow0$ proves the dimension-one assertion for increase under multiplication by $m$.

Unimodular transformations preserve digit tails up to a finite shift by Serret's theorem, hence preserve both dimensions by (1) and \eqref{minimax}. Equivalently, one can check this for translations, inversion and reflection, which generate the group. Smith normal form gives $A=UBV$ projectively with $U,V$ unimodular, as the entries of the representative have gcd one. For each $C\in\SL_2(\Z)$ congruent to the identity modulo $m$, the matrix $BCB^{-1}$ is unimodular. Thus every increasing witness $z$ for $B$ gives one for $A$ at $x=V^{-1}Cz$.

These $x$ meet every open interval for each irrational $z$. Indeed conjugates by integral unimodular matrices of the translations by $mn$ belong to the same congruence subgroup, and the images tend to the chosen rational cusp as $n\to\infty$. The countably many preimages of an interval therefore cover the witness set. On intervals away from poles the transformations are locally bi-Lipschitz. Countable stability of Hausdorff dimension gives the full lower bound in each interval. Finally apply the increase assertion to $A^{-1}$ on the image of a smaller interval avoiding the pole and pull back to obtain decrease. The inverse has the same primitive absolute determinant.
\end{proof}

\section{Full-past payoffs for quasi-Bernoulli references}\label{full}

Let $\mu$ be a stationary probability on a finite alphabet of size $q\ge2$ with all cylinders positive and with a constant $C$ such that
\begin{equation}\label{qb}
 |\log\mu(uv)-\log\mu(u)-\log\mu(v)|\le C .
\end{equation}
All $\gamma_K$ satisfy this with a common constant. Indeed the conditional density $(1+t)/(1+ut)^2$ of the future given the exact past has uniformly bounded ratio to Gauss density, and averaging and summing over lifts preserve these bounds.

For a fixed infinite sequence $y$ let $\calV$ be the set of weak limits of its sliding empirical process measures $n^{-1}\sum_{i=0}^{n-1}\delta_{S^i y}$ for the left shift $S$. This is a compact set of invariant measures. For invariant $\xi$ put
\[
 j(\xi)=\lim_{l\to\infty}\frac1l\E_\xi[-\log\mu(Y_1^l)],
 \qquad h(\xi)=\lim_{l\to\infty}l^{-1}H_\xi(Y_1^l).
\]
Here $Y_i^j$ denotes the word in positions $i$ through $j$. By \eqref{qb} the error of the $l$th cross-entropy approximation is at most $C/l$, by splitting into equal blocks with bounded remainder. Thus $j$ is continuous and affine. One-step probabilities given any prefix are bounded below by $e^{-C}\min_a\mu(a)$, and hence bounded away from one. In particular $j$ is uniformly positive. The entropy $h$ is the decreasing limit of the continuous functions $H_r$.

A finite-state gambler has a fixed starting state, deterministic update from state and next symbol, and a probability vector in every state. Its assigned likelihood $Q(y_1^n)$ is the product of its successive bets. The full-past capital at exponent $s$ is $Q(y_1^n)/\mu(y_1^n)^s$.

\begin{thm}\label{vari}
The ordinary and strong thresholds for this capital are, respectively,
\begin{equation}\label{form}
        \inf_{\xi\in\calV}\frac{h(\xi)}{j(\xi)}
   \qquad\text{and}\qquad
        \max_{\xi\in\calV}\frac{h(\xi)}{j(\xi)} .
\end{equation}
Strictly above threshold one can achieve positive exponential growth along a subsequence, respectively at all sufficiently large times. If $\mu$ is ergodic, $h(\xi)=j(\xi)$ holds only for $\xi=\mu$.
\end{thm}
\begin{proof}
Along any subsequence with empirical limit $\xi$, $-n^{-1}\log\mu(y_1^n)\to j(\xi)$. Indeed split the word into blocks of length $l$ in each of the $l$ phases. Average \eqref{qb} across phases. The error per symbol is at most $C/l+O_l(1/n)$ relative to the sliding normalized block cost. Pass first to the subsequence limit and then let $l$ grow.

For the converse take a further joint empirical limit of the states before betting and the symbols. It is stationary and respects the deterministic update. With state $Z_i$ before symbol $Y_i$, the limiting log likelihood per symbol is at most $-H(Y_1\mid Z_1)$ by Gibbs' inequality. A bet that actually ruins capital can be discarded. Also
\[
 H(Y_1^l)\le H(Z_1)+\sum_{i=1}^l H(Y_i\mid Z_i)
           = H(Z_1)+l H(Y_1\mid Z_1).
\]
Consequently the upper growth rate on this subsequence is at most $s j(\xi)-h(\xi)$. Below the ordinary threshold this is uniformly negative. Below the strong threshold a single strictly negative subsequence suffices. The maximum in \eqref{form} exists by upper semicontinuity.

For achievability above the ordinary threshold choose one $\xi$ and a fixed $r$ with $H_r(\xi)<s j(\xi)$. Above the strong threshold choose one $r$ with this inequality uniformly on $\calV$. This is possible by compactness, since the functions $H_r$ decrease to $h$. In both cases reserve a positive margin. Fix a long block length $l>r$. For $w$ of length $l$ write $P_w$ for its internal empirical $(r+1)$-law. Assign each block probability proportional to
\[
                 \exp\big(-(l-r)H_r(P_w)\big).
\]
The normalizer is at most $q^r(l+1)^{q^{r+1}}$. Indeed, given the initial $r$ symbols and the ordered successor lists at each context one reconstructs the word. The product of multinomial counts at a fixed type is bounded by the exponential of its total conditional entropy. The weights before normalization are rational products of empirical transition probabilities. Betting by prefix conditionals and resetting at each block uses finitely many states.

By concavity the sum of the internal entropy terms is at most $(n-r)H_r(P_{y_1^n})$. Pool all counted transitions and then add the omitted boundary transitions, which cannot decrease total conditional entropy. The incomplete block costs $O_{r,l}(1)$. The extra log loss per symbol is at most
\[
 \frac{r\log q+q^{r+1}\log(l+1)}l+o(1).
\]
Choose $l$ to fit inside the margin. This gives the promised growth.

Finally, if $h(\xi)=j(\xi)$ then the block divergences satisfy
$\KL(\xi_l\Vert\mu_l)\le C$, since $H_\xi(Y_1^l)\ge l h(\xi)$. This implies $\xi\ll\mu$. For an event $E$ in a finite prefix algebra, binary data processing gives $\xi(E)\log(1/\mu(E))\le C+\log 2$, and the bound extends by approximation. Under ergodicity of $\mu$ the $\mu$-typical set for all cylinders has full $\xi$ measure. Integrating the time averages using invariance gives $\xi=\mu$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{detect}]
Choose $K$ preserving a word witnessing nonnormality. Some empirical limit then differs from $\gamma_K$, an ergodic factor of the Gauss process. Theorem~\ref{vari} gives an ordinary threshold strictly below one, with exponential growth along a subsequence at exponent one. For a normal point every truncated empirical limit is the reference law, by finite approximation of wildcard cylinders, and the converse bound gives the claim.
\end{proof}

\begin{cor}
Theorem~\ref{rigid} holds also for the full-past thresholds of Theorem~\ref{vari} after taking the infimum over $K$.
\end{cor}
\begin{proof}
On the constructed points each visible empirical set is a singleton. The proof of Proposition~\ref{slope} applies with $H_r,J_{K,r}$ replaced by $h,j$, taking the cross-entropy limit for each $K$. For the periodic part the same small-$K$ bound holds by averaging over context lengths, and the exact large-$K$ cost is $A_m$. Finite shifts preserve all empirical sets.
\end{proof}

\section{Disjoint sampling and the order of the limits}

For fixed visible alphabet and reference as in \eqref{qb}, let $P_{n,l}$ count length-$l$ words in the first $n$ symbols either at every position or on disjoint blocks in one fixed phase, normalized to a law. Discard incomplete words. Define
\[
             b_{n,l}=\frac{H(P_{n,l})}{-\sum_w P_{n,l}(w)\log\mu(w)} .
\]
\begin{prop}\label{blocks}
For either sampling convention the limits
$\lim_{l\to\infty}\liminf_{n\to\infty} b_{n,l}$ and
$\lim_{l\to\infty}\limsup_{n\to\infty} b_{n,l}$ are the two values in \eqref{form}.
\end{prop}
\begin{proof}
Fix $l$ and pass to a limit $P$ with sliding process limit $\xi$. For disjoint sampling pass further to an $S^l$-invariant empirical limit $\theta$ of the starts. Then $P=\theta_l$ and $\xi=l^{-1}\sum_{i=0}^{l-1}S^i_*\theta$. For sliding sampling simply use $\theta=\xi$. For every fixed $r<l$,
\[
 h(\xi)\le H(P)/l\le H_r(\xi)+r\log q/l,\qquad
 \left|-l^{-1}\sum P(w)\log\mu(w)-j(\xi)\right|\le C/l.
\]
For the lower entropy bound, reveal the phase and cover a length-$n$ word by at most $n/l+2$ whole blocks. For the upper bound apply the chain rule, pay $r\log q$ for the beginning and pool the internal contexts by concavity, supplying missing phases to bound the sum by $lH_r(\xi)$. The cost bound follows by \eqref{qb} on whole blocks under $\theta$, since shifting by a fixed phase changes total cost by $O_l(1)$. Every $\xi$ can be used along a further subsequence for each $l$. The bounds squeeze the lower limit by selecting a near-minimizer. For the upper limit use that $\max_{\calV} H_r/j$ decreases to $\max_{\calV}h/j$ by compactness.
\end{proof}

\subsection{Separation from the finite-context infimum}

The order of operations matters in interpreting the disjoint-block question in \cite[Section 8]{NPA}. Even taking the infimum over all lengths of the whole-word ratios can differ from (1). Choose a digit sequence typical under every power of the shift for independent digits $1,2$ of probabilities $p=999/1000,1-p$. At every precision the block entropy is $l H(p,1-p)$. For $K=2,r=1$ the context cost per symbol is at least
\[
 p^2\log\left(\frac{\log(4/3)}{\log(10/9)}\right)>1,
\]
by retaining only transition $11$. Every whole-word cost per symbol, in contrast, is less than $0.964$.

Here are details of the uniform estimate. Write $\phi=(1+\sqrt5)/2$. For ordinary digits $\gamma(1^l)\ge\phi^{-2l}$. Indeed the endpoints are $F_l/F_{l+1},F_{l+1}/F_{l+2}$ with $F_0=0,F_1=1$. Integration and Cassini's identity bound the mass below by
\[
       \frac1{(\log 2)\max(F_{l+2}^2,F_{l+1}F_{l+3})}.
\]
For $l\ge3$ the maximum divided by $\phi^{2l}$ is at most $\phi^4(1+\phi^{-8})^2/5<1/\log 2$ by Binet's formula. For $l=1,2$ use the exact masses $\log(4/3)/\log2$ and $\log(10/9)/\log2$. Since $T_2\le2T_1$ entrywise, the two positive linear factors in the denominator of the inverse-branch Gauss integrand
\[
 \frac{1}{(\log 2)(q+tq_-)(q+p_l+t(q_-+p_-))}
\]
each increase by at most $2^{\#2}$ on replacing ones by twos. Here $p_l/q$ is the convergent and $p_-/q_-$ its predecessor. Thus $\gamma(w)\ge 4^{-\#2}\phi^{-2l}$. Coarsening only increases cylinder mass. The normalized expected cost is at most $2\log\phi+(1-p)\log 4<0.964$ as claimed. This separates (1) from both the infimum and the large-block limit of the disjoint whole-word ratios.

Another possible convention is to keep only the final conditional prediction in each disjoint $(r+1)$-word. With independent fair digits $1,2$ at odd sites and constant $1$ at even sites, this gives zero already at $r=1$ starting at the first site. Sliding prediction has positive dimension by the parity and bounded-cost argument following \eqref{pair}. These observations distinguish explicit definitions. They do not identify every possible normalization of disjoint sampling.


\begin{thebibliography}{9}
\bibitem{NPA} S. Nandakumar, S. Pulari and Akhil S.
Finite-State Dimension for Continued Fractions: Betting, Entropy and Normality.
\emph{51st International Symposium on Mathematical Foundations of Computer Science}, LIPIcs 386, article 39 (2026).
\href{https://doi.org/10.4230/LIPIcs.MFCS.2026.39}{doi:10.4230/LIPIcs.MFCS.2026.39}.
\bibitem{Van} J. Vandehey. Non-trivial matrix actions preserve normality for continued fractions.
\emph{Compositio Mathematica} 153 (2017), 274--293.
\href{https://doi.org/10.1112/S0010437X16007740}{doi:10.1112/S0010437X16007740}.
\end{thebibliography}
\end{document}